\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,tikz}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalize,noabbrev,nameinlink]{cleveref}
\hypersetup{pdftitle={A 4/3-rounding for the half-integral 2-edge-connected spanning subgraph problem}}

\newcommand*{\ECSSP}{\hbox{\textsc{2-ECSSP}}}

\DeclareMathOperator{\PEC}{P\textsubscript{2EC}}
\DeclareMathOperator{\LPEC}{LP\textsubscript{2EC}}
\DeclareMathOperator{\supp}{supp}
\newcommand*{\R}{\mathbb{R}}
\newcommand*{\Q}{\mathbb{Q}}
\newcommand*{\transp}{\mathsf{T}}
\newcommand{\bup}[1]{\ensuremath{{#1}^{\uparrow}}}
\newcommand\restr[2]{{\left.\kern-\nulldelimiterspace #1\right|_{#2}}}

\DeclarePairedDelimiter\card{\lvert}{\rvert}
\newcommand{\target}{\chi^{I(x)}+\tfrac23\chi^{J(x)}}

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\setlist{itemsep=.3em,topsep=.5em,leftmargin=*}
\definecolor{accent}{RGB}{0,94,100}
\tikzset{vertex/.style={circle,fill=black,inner sep=1.55pt},
         fixed/.style={line width=1.8pt},
         halfedge/.style={line width=.75pt,densely dashed},
         used/.style={draw=accent,line width=1.15pt}}
\title{A $4/3$-rounding for the half-integral\\2-edge-connected spanning subgraph problem}
\author{Gabriel de Azevedo\thanks{Cornell University.}}
\date{}
\begin{document}
\maketitle
\vspace{-2.7em}
\begin{abstract}
The 2-edge-connected spanning subgraph problem (\ECSSP) asks for a minimum-cost set of edges meeting every cut of an undirected graph at least twice.
We give a polynomial-time $4/3$-rounding algorithm for any half-integral solution of the standard cut relaxation.
The factor is tight even for instances with $\{0, 1\}$ costs.

For every 3-edge-connected graph, we also construct in polynomial time a distribution on 2-edge-connected spanning subgraphs in which each edge appears with probability $7/9$.
This improves Haddadan and Newman's algorithmic bound of $7/8$~\cite{HN} and matches Legault's existence bound for cubic graphs~\cite{Legault}.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $G=(V,E)$ be an undirected loopless graph, with parallel edges treated as distinct.
For $\varnothing\neq S\subset V$, the \emph{cut} $\delta(S)$ consists of the edges joining its two \emph{shores} $S$ and $\overline S=V\setminus S$.
Here $\subset$ denotes proper inclusion.
A graph is $k$-edge-connected if each cut has at least $k$ edges.
For a vector $x$ indexed by $E$, write $x(F)=\sum_{e\in F}x_e$ for $F\subseteq E$.

Given $G$ and a cost vector $c\in\Q_{\geq 0}^E$, the \emph{2-edge-connected spanning subgraph problem} (\ECSSP) consists of finding a minimum-cost 2-edge-connected spanning subgraph of $G$.
The usual linear relaxation $\LPEC(G,c)$ has feasible region $\PEC(G)$ and takes the form
\begin{align*}
 \text{Minimize }&\, c^\transp x\\
 \tag*{$\LPEC(G,c)$}
 \text{subject to }&\, x(\delta(S))\geq 2
                       \quad\text{for each }\varnothing\neq S\subset V,\\
                  &\, x\in[0,1]^E.
\end{align*}
A vector $x\in\PEC(G)$ is \emph{half-integral} if $x_e\in\{0,1/2,1\}$ for every $e\in E$.
Restrict $G$ to the \emph{support} $\supp(x)=\{e\in E:x_e>0\}$.
The sets of \emph{integral edges} and \emph{half-edges} are, respectively,
\[
 I(x)\coloneqq\{e\in E:x_e=1\}
 \qquad\text{and}\qquad
 J(x)\coloneqq\{e\in E:x_e=1/2\}.
\]
Write $I,J$ when $x$ is clear. For a positive integer $r$, let $[r]=\{1,\ldots,r\}$.
A spanning subgraph is identified with its edge set $F$.
Its \emph{characteristic vector} $\chi^F$ has entry one on $F$ and zero elsewhere.

\begin{theorem}\label{th:main}
Given a graph $G=(V,E)$ and a half-integral vector $x\in\PEC(G)$, one can find, in polynomial time, 2-edge-connected spanning subgraphs $H_1,\ldots,H_r$ of $G$ and coefficients $\lambda_1,\ldots,\lambda_r\in\Q_{\geq 0}$ such that
\begin{equation}\label{eq:main}
 \sum_{i\in[r]}\lambda_i=1
 \qquad\text{and}\qquad
 \sum_{i\in[r]}\lambda_i\chi^{H_i}= \target.
\end{equation}
Moreover, $r\leq\card{J(x)}+1$.
\end{theorem}

\Cref{th:main} attains the coefficient $2/3$ conjectured in~\cite{Az} for every half-edge.
Taking a cheapest member of the combination improves the $5/3$-rounding of~\cite[Theorem~20 and Corollary~21]{Az} to $4/3$.
\begin{corollary}\label[corollary]{cor:cost}
Given $G$, $c$ and a half-integral vector $x\in\PEC(G)$, one can find in polynomial time a 2-edge-connected spanning subgraph $H$ of $G$ such that
\[
 c(H)\leq c(I(x))+\tfrac23 c(J(x))
        =\tfrac43c^\transp x-\tfrac13c(I(x)).
\]
\end{corollary}

The factor $4/3$ is tight even when $x$ is an optimum solution of $\LPEC(G,c)$.
Take a star with three leaves, give its edges cost zero and add a unit-cost edge between each pair of leaves.
Assigning value one to the star edges and $1/2$ to the triangle edges gives a feasible solution of cost $3/2$.
Each leaf needs at least one unit of value from the triangle, so summing over the leaves gives the lower bound $3/2$.
An integral solution needs at least two edges of the triangle, and any two suffice.
Thus the integrality ratio of $\LPEC$ on instances admitting a half-integral optimum is exactly $4/3$.

\paragraph{Removable matchings.}
Call a set $M\subseteq E$ \emph{removable} if $G-M$ is 2-edge-connected.
In a \emph{cubic} graph every vertex has degree three and must retain at least two edges.
Thus a removable set is a matching, since no two of its edges can share an endpoint.

\begin{corollary}\label[corollary]{cor:matching}
Let $G=(V,E)$ be a 3-edge-connected cubic graph and let $J\subseteq E$ contain no cut of size three.
In polynomial time one can construct a distribution on removable matchings $M\subseteq J$ such that $\Pr(e\in M)=1/3$ for each $e\in J$.
\end{corollary}
\begin{proof}
Give value $1/2$ to $J$ and one to $E\setminus J$.
Every cut of size three contains an integral edge and every larger cut has value at least two.
Apply \cref{th:main} and take complements.
\end{proof}

A cycle cover $C$ is a spanning 2-regular subgraph. It can serve as $J$ since it meets every cut in an even number of edges.
Haddadan and Newman~\cite[Theorem~3.2]{HN} construct a convex combination with average $\chi^E-\tfrac{3}{16}\chi^C$ for a cycle cover meeting every cut of size three.
\Cref{cor:matching} gives $\chi^E-\tfrac13\chi^C$ for every cycle cover.
\Cref{sec:applications} gives coefficient $7/9$ on every edge of any 3-edge-connected graph.
For 4-regular 4-edge-connected graphs on at least three vertices, it also establishes the $2/3$ bound conjectured in~\cite{Az} for \emph{simple} 2-edge-connected spanning subgraphs.

\section*{Related work}
\addcontentsline{toc}{section}{Related work}

An early result on half-integral rounding for \ECSSP{} concerns the weighted tree augmentation problem.
Cheriyan, Jord\'an and Ravi~\cite{CJR} gave a $4/3$-rounding for half-integral solutions of its standard cut relaxation.
Their result extends to instances of \ECSSP{} in which the integral edges induce a connected spanning subgraph~\cite[Theorem~26]{Az}.
Iglesias and Ravi~\cite{IR} generalized the tree augmentation result, obtaining a $2/(1+\alpha)$-rounding whenever every positive link variable has value at least $\alpha$.
For arbitrary fractional solutions, Cheriyan et al.~\cite{CKKK} exhibited a family of tree augmentation instances whose integrality ratios approach $3/2$.

For the general half-integral \ECSSP{}, a $5/3$-rounding was obtained in~\cite{Az}.
Recently, Hommelsheim and Kollenberg~\cite{HK} used this result to obtain a $(2-1/(5M+3))$-approximation for \ECSSP{} on simple graphs when all edge costs are positive and the ratio between the largest and smallest costs is at most $M$.

For the related 2-edge-connected spanning multisubgraph problem, Carr and Ravi~\cite{CR} established an upper bound of $4/3$ on the integrality ratio for instances admitting a half-integral optimum.
Boyd et al.~\cite{Boyd} subsequently gave a polynomial-time algorithm attaining this bound.
Both results allow multiple copies of an edge, a distinction that is essential in their splitting-off constructions.

Another related line of work concerns uniform covers of highly edge-connected graphs.
Haddadan, Newman and Ravi~\cite{HNR} gave polynomial-time constructions of convex combinations of 2-edge-connected spanning subgraphs with uniform coefficients $8/9$ for 3-edge-connected cubic graphs and $3/4$ for 4-regular 4-edge-connected graphs.
Haddadan and Newman~\cite{HN} subsequently improved the former coefficient to $7/8$ for arbitrary 3-edge-connected graphs.

For the minimum cardinality problem on 3-edge-connected cubic graphs with $n$ vertices, Boyd, Iwata and Takazawa~\cite{BIT} gave a polynomial-time algorithm that finds a 2-edge-connected spanning subgraph with at most $6n/5$ edges.
Takazawa~\cite{Tak} improved this bound to $7n/6-1$ for bipartite graphs.
Legault~\cite{Legault} established the existence of a subgraph with at most $7n/6$ edges for all 3-edge-connected cubic graphs through a stronger uniform cover result.
\Cref{sec:applications} gives a polynomial-time construction attaining Legault's bound.

\section{Proof of the main result}\label{sec:mainproof}

Write $b(x)\coloneqq\target$.
A \emph{solution} of $(G,x)$ is a 2-edge-connected spanning subgraph containing $I(x)$.
A distribution on solutions has the average $b(x)$ prescribed by \cref{th:main} if and only if each half-edge is omitted with probability $1/3$.
The task is to choose these omissions jointly so that every cut retains at least two edges in every outcome.

\subsection{Reduction to cubic graphs}\label{sec:reduction}

In a cubic graph, feasibility forces at least one integral edge at each vertex.
If the other two edges $e,f$ are half-edges, a solution can omit at most one of them.
Under the prescribed average, omitting $e$, omitting $f$ and retaining both must therefore each occur with probability $1/3$.

The first reduction makes this local structure available in every instance.
Theorem~33 of~\cite{Az} reduces the problem to \emph{almost uniform} instances, in which the edge values at each vertex sum to two or $5/2$.
A further splitting of vertices makes the support cubic.
Identifying all copies of each original vertex projects a subgraph back to $G$.

\begin{proposition}[Cubic reduction, proof in \cref{sec:almost}]\label[proposition]{prop:cubic}
Given a half-integral $x\in\PEC(G)$ with $\card V\geq2$, one can construct a cubic graph $G''$ and a half-integral $x''\in\PEC(G'')$ with one or two integral edges at each vertex.
For every $\alpha\geq0$, a convex combination of 2-edge-connected spanning subgraphs of $G''$ with average at most $\alpha x''$ projects to one on $G$ with average at most $\alpha x$ and the same multipliers.
Both steps take polynomial time.
\end{proposition}

The one-vertex case is immediate.
Otherwise, suppose the cubic combination has average $b(x'')\leq\tfrac43 x''$.
Since an edge occurs at most once in a subgraph, \cref{prop:cubic} bounds the projected average $y$ coordinatewise by
\[
                 y\leq\min\{\chi^E,\tfrac43 x\}=b(x).
\]
Add every missing integral edge.
For each half-edge $e$, add $e$ to a fraction of the subgraphs omitting it until its coefficient reaches $2/3$.
This splits at most one multiplier per edge and preserves 2-edge-connectivity.
It therefore suffices to solve the cubic case.

\subsection{Reduction to essentially 4-edge-connected graphs}\label{sec:induction}

A graph is \emph{essentially 4-edge-connected} if it is 3-edge-connected and every cut of size three isolates a vertex.
The observation in \cref{sec:reduction} extends to every cut of size three, since a solution must retain at least two edges of the cut.
The individual edge probabilities therefore determine the distribution of the surviving edges on the cut.
This allows the two shores to be treated independently and their solutions combined afterwards.

Induct on the number of vertices of a cubic graph $G$.
Allow any feasible half-integral vector $x$, since a recursive step can leave three integral edges at a vertex.

\paragraph{Suppression and base cases.}
Feasibility forces both edges at a vertex of degree two to be integral.
Thus a path of integral edges whose internal vertices have degree two may be contracted to a single edge.
This \emph{suppresses} its internal vertices.
If the graph is a circuit, it is already a solution.

On two vertices with three parallel edges, take three copies of the graph and omit each half-edge from a different copy.
On $K_4$, the only essentially 4-edge-connected cubic graph on four vertices, omit the half-edges of each of its three perfect matchings in turn.
Each resulting subgraph contains a spanning circuit and the uniform average is $b(x)$.

\paragraph{Small cuts.}
For a cut $D$, the \emph{cut pattern} of a solution $H$ is $H\cap D$.
Contract each shore in turn, retaining the values of the surviving edges.
Each new cut lifts to one of $G$, so feasibility persists.
The idea of gluing solutions of the two contractions by matching their cut patterns goes back to Carr and Ravi~\cite{CR}.
For cuts of size three, the argument follows the formulation for subgraphs given by Haddadan and Newman~\cite[Lemma~A.3]{HN}.

\begin{proposition}[Gluing, proof in \cref{sec:gluing}]\label[proposition]{prop:glue}
Let $D$ be a cut of at most three edges and let $(G_1,x_1),(G_2,x_2)$ be the two contractions.
Solutions agreeing on $D$ glue to a solution of $(G,x)$.
Pairing by cut pattern combines distributions with averages $b(x_1),b(x_2)$ into one with average $b(x)$.
\end{proposition}

On both sides, each $e\in D\cap J$ is the sole omission with probability $1/3$, and $D$ survives intact with probability $1-\card{D\cap J}/3$.

A cut is \emph{nontrivial} if both shores contain at least two vertices.
If $D$ has size two or is a nontrivial cut of size three, both contractions are smaller.
After suppression, apply induction to each side and then \cref{prop:glue}.

\subsection{Averaging a split}\label{sec:local}

Suppose now that $G$ is essentially 4-edge-connected and has more than four vertices.
A cut of four half-edges explains why the preceding gluing argument stops here.
One side might omit $\varnothing,\{a,b\},\{c,d\}$ with equal probabilities, the other $\varnothing,\{a,c\},\{b,d\}$.
Each edge has the right probability, yet the only common pattern retains all four.
We shall split off inside one shore, carrying the exterior along in each branch.

\paragraph{The unit of cancellation.}
Suppose half-edges $e$ and $f$ meet at a vertex whose third edge is integral.
Deleting $e$ forces us to \emph{promote} $f$ to value one.
In units of $1/3$, deleting $e$ saves two and promoting $f$ costs one.
Charge one unit of the saving to each end of $e$.
At the end shared with $f$ the change is then $\chi^f-\chi^e$, where $\chi^e$ denotes a unit vector.
Deleting $f$ reverses this change.

For example, if the integral edges form a perfect matching and all deletions on a circuit of half-edges are feasible after the two promotions, delete a uniformly chosen edge of that circuit and suppress its endpoints.
Each exchange is reversed exactly once.
This is a local version of the deletion average of Legault~\cite{LegaultThesis}, following Boyd and Legault~\cite{BL}.
A cut of four half-edges can forbid such a deletion if neither promotion crosses it.
We can instead save just \emph{one} unit on an edge by restoring it with probability $1/3$.

\paragraph{A split with two alternatives.}
Consider an integral edge $uv$ with half-edges $a,b$ at $u$ and $c,d$ at $v$.
Remove $u,v$ and put one new half-edge $X$ between the far ends of $b,d$.
Suppose the promotions at the far ends of $a,c$ ensure feasibility and leave $X$ at value $1/2$.
If $X$ survives, replace it by the path $b,uv,d$.
Otherwise insert the path $a,uv,c$.
This adapts the splitting-off construction for multisubgraphs of Carr and Ravi~\cite{CR} and Boyd et al.~\cite{Boyd}.
At the prescribed average, $b,d$ still have coefficient $2/3$ and $a,c$ have coefficient $1/3$.
Thus $a,c$ each pay for an exchange at just their far end.

The proof pairs the exchanges \emph{before} recursing.
An auxiliary edge records two opposite exchanges at a common vertex by joining the two far ends.
A circuit of such edges specifies the branches of the recursion (\cref{fig:circuit}).
The cancellations work even on the edges inside the pieces removed by the splits.

\paragraph{Lifts.}
An \emph{integral affine lift} from $(G',x')$ to $(G,x)$ is a map $M(z)=a+Bz$ with integral $a,B$ taking every solution vector of $(G',x')$ to a solution vector of $(G,x)$.
A constant lift specifies a solution directly.
By affinity, the prescribed average $b(x')$ lifts to $M(b(x'))$.

\begin{proposition}[Local reduction, proof in \cref{sec:split}]\label[proposition]{prop:local}
Let $G$ be an essentially 4-edge-connected cubic graph on more than four vertices and let $x\in\PEC(G)$ be half-integral.
In polynomial time one can find smaller feasible half-integral cubic instances $(G_i,x_i)$, integral affine lifts $M_i$ to $(G,x)$ and nonnegative rational weights $\lambda_i$ such that
\begin{equation}\label{eq:local}
        \sum_i\lambda_i=1
        \qquad\text{and}\qquad
        \sum_i\lambda_i M_i(b(x_i))=b(x).
\end{equation}
A constant lift needs no smaller instance and contributes its constant value with weight $\lambda_i$.
The weights may all be taken equal, with repetitions and $O(\card E)$ terms.
\end{proposition}

\paragraph{Completing the induction.}
Choose $i$ with probability $\lambda_i$, solve the smaller instance by induction and apply $M_i$.
The expected vector conditional on $i$ is $M_i(b(x_i))$, so~\eqref{eq:local} gives the required average.
Together with the base cases and \cref{prop:glue}, this proves existence for all cubic instances.

\subsection{Polynomial-time construction}\label{sec:implementation}

Expanding every branch of the induction could generate exponentially many instances.
The crucial feature of \cref{prop:local} is that the contribution $\lambda_i M_i(b(x_i))$ is known \emph{before} solving $(G_i,x_i)$.
Carath\'eodory's theorem therefore allows the algorithm to shorten the list of unfinished instances.
For instance, if all lifts take values in $\R^E$, then $\card E+1$ entries suffice to preserve the sum of their contributions and their total weight.

Gluing also requires information about the two sides of each cut.
For a cut $D$ of size at most three, feasibility gives $\card{D\cap J}\leq2$.
Thus at most three extra coordinates per instance suffice to record the weights of all cut patterns.
This permits a single recursive call to process the smaller shores of several cuts.
Grouping these calls by the sizes of the instances gives bounded branching and logarithmic depth.

\begin{proposition}[Polynomial-time implementation, proof in \cref{sec:batch}]\label[proposition]{prop:batch}
Given a cubic graph $G$ and a half-integral $x\in\PEC(G)$, the induction using \cref{prop:glue,prop:local} constructs a convex combination of solutions with average $b(x)$ in polynomial time, including the computation of its rational multipliers.
\end{proposition}

\begin{proof}[Conclusion of the proof of \cref{th:main}]
For $\card V\geq2$, apply \cref{prop:cubic} and construct the cubic combination by \cref{prop:batch}.
The projection and edge additions in \cref{sec:reduction} give average $b(x)$ in polynomial time.
Only the $\card{J(x)}$ half-edge coordinates vary among the resulting subgraphs.
Preserving these coordinates and total weight one requires at most $\card{J(x)}+1$ positive weights by Carath\'eodory's theorem.
A basic solution of the corresponding linear system with nonnegative weights gives this bound in polynomial time.
\end{proof}

\section{Preliminaries}\label{sec:prelim}

\subsection{Graphs and cuts}\label{sec:cuts}

The \emph{order} of $G$ is $\card V$.
A \emph{bridge} is an edge whose deletion increases the number of connected components.
In a multigraph, two parallel edges form a circuit of length two.

For $F\subseteq E$ and disjoint $S,W\subseteq V$, let $\delta_F(S,W)$ be the set of edges of $F$ joining $S$ to $W$, and let $d_F(S,W)=\card{\delta_F(S,W)}$.
Write $\delta_F(S)=\delta_F(S,\overline S)$ and $d_F(S)=\card{\delta_F(S)}$.
For singletons write $d_F(v)$ and $\delta_F(v)$.
The subscript can be a graph in place of its edge set and is omitted when clear.
Two shores $R,X$ \emph{cross} if all four \emph{corners} $R\cap X$, $R\setminus X$, $X\setminus R$ and $\overline{R\cup X}$ are nonempty.

In a cubic graph each singleton has degree three.
Thus $G$ is \emph{essentially 4-edge-connected} if and only if $d_G(S)\geq4$ whenever $2\leq\card S\leq\card V-2$.

The \emph{size} of a cut is $d_G(S)$ and its \emph{value} under $x$ is $x(\delta(S))$.
The \emph{weighted degree} or $x$-degree of $v$ is $x(\delta(v))$.
For half-integral $x$, let $2x$ denote the multigraph with $2x_e$ copies of each edge $e$.
Then
\[
           d_{2x}(S)=2x(\delta(S))=d_G(S)+d_{I(x)}(S),
\]
where $G$ is restricted to $\supp(x)$.
Thus $x\in\PEC(G)$ if and only if $2x$ is 4-edge-connected.
An instance is almost uniform precisely when every vertex of $2x$ has degree four or five.

\subsection{Graph operations}\label{sec:graphops}

\emph{Contracting} $S$ identifies its vertices, discards loops and keeps parallel edges distinct.
If $E'$ is the set of surviving edges, the new vector is the restriction $\restr{x}{E'}$.
Each cut of the contraction lifts to a cut of the same value, so contraction preserves feasibility.

An \emph{expansion} replaces a vertex $v$ by a graph $B$ and assigns each edge formerly incident with $v$ an endpoint in $B$, its \emph{attachment}.
In the reduction of~\cite[Theorem~33]{Az}, $\bup{v}$ denotes the \emph{blow-up} of $v$, the circuit of half-edges replacing it.
The map $\varphi$ sends each vertex of the expanded graph to the original vertex it represents.
The \emph{projection} $\varphi(H')$ of a subgraph $H'$ identifies vertices with the same image and discards loops.

\emph{Splitting off} two edges $uv,vw$ with $u\neq w$ replaces them by a single edge $uw$.
If $v$ has degree two, removing the isolated vertex as well \emph{suppresses} $v$.
The inverse, \emph{subdivision}, replaces an edge by a path through a new vertex.

\subsection{Convex combinations}\label{sec:combinations}

A convex combination $y=\sum_i\lambda_i\chi^{H_i}$ assigns probability mass $\lambda_i$ to entry $i$, so $y_e$ is the probability that $e$ survives.
Its \emph{support} consists of the indices with positive mass.
The combination is \emph{dominated} by $z$ if $y_e\leq z_e$ for every edge $e$.

A \emph{coupling} of two distributions is a joint distribution with the prescribed marginals.
If the two sides of a cut $D$ give the same distribution on patterns $H_i\cap D$, first sample a common pattern, then sample each side conditionally on it.

For vectors $a_i\in\R^k$, a nonnegative solution of $\sum_i\mu_i a_i=y$ is \emph{basic} if the columns with positive weights are linearly independent.
If these columns are dependent, move the positive weights along a dependence until one vanishes, keeping all weights nonnegative.
Repeating gives a basic solution with at most $k$ positive weights.
This is the conic form of Carath\'eodory's theorem.
Replacing $a_i$ by $(1,a_i)$ preserves total mass as well, giving the bound $k+1$ for convex combinations.

\section{Cubic reduction and gluing}\label{sec:cubic}

\subsection{From the almost uniform case to cubic graphs}\label{sec:almost}

The reduction of~\cite[Theorem~33]{Az} bounds the weighted degree.
The next step makes each ordinary degree three while keeping the same bound on the weighted degree.

\begin{proof}[Proof of \cref{prop:cubic}]
Apply~\cite[Theorem~33]{Az} to obtain $(G',x')$ and the projection $\varphi$ back to $G$.
On the support of $x'$, feasibility and the degree bound give
\begin{equation}\label{eq:almost}
 4\leq 2x'(\delta(v))=d_{G'}(v)+d_{I(x')}(v)\leq5
 \qquad\text{for each }v\in V(G').
\end{equation}
Whenever $d_{G'}(v)\neq3$, move edges of total value one from $v$ to a new vertex $u$ and join $u$ to $v$ by edges of total value one.
\begin{itemize}
 \item If $d_{G'}(v)=2$, both incident edges are integral. Move one of them to $u$ and add two parallel half-edges between $u$ and $v$.
 \item If $d_{G'}(v)\in\{4,5\}$, at most one incident edge is integral by~\eqref{eq:almost}. Move any two half-edges to $u$ and add one integral edge $uv$.
\end{itemize}
In both cases $u$ has degree three and weighted degree two.
The degree of $v$ moves one step towards three and its weighted degree stays unchanged.

A cut keeping $u,v$ together retains its value.
For a cut separating them, put $u$ on the side of $v$ to recover the old cut.
If both old shores are nonempty, the new edges pay for the possible loss of at most one on the moved edges.
Otherwise the new cut isolates $u$ and has value two.

Thus feasibility and~\eqref{eq:almost} persist.
After at most two steps per vertex of $G'$, the graph is cubic and~\eqref{eq:almost} gives the required degrees.
Contracting the new edges preserves 2-edge-connectivity and all coordinates in $E(G')$, giving an average dominated by $\alpha x'$.
Now apply $\varphi$.
\end{proof}

The observation following the proof of Theorem~33 in~\cite{Az} gives a useful special case.
If $x(\delta(v))$ is integral for every $v$, the construction gives $x'$-degree two throughout each blow-up $\bup{v}$.
The operation above preserves this property, so $I(x'')$ is a perfect matching and $J(x'')$ is a cycle cover.

\subsection{Gluing along small cuts}\label{sec:gluing}

The proof of \cref{prop:glue} uses the small-cut gluing argument of Carr and Ravi~\cite{CR} in the form given for subgraphs in~\cite{HN}.
The following criterion allows a contracted shore to be expanded inside a solution.

\begin{lemma}[Expansion]\label[lemma]{lem:expand}
Let $H$ be 2-edge-connected and suppose $H-v$ is connected.
Replacing $v$ by a connected graph $B$ preserves 2-edge-connectivity if each bridge of $B$ separates two attachments.
The hypothesis on $H-v$ holds whenever $d_H(v)\leq3$.
\end{lemma}
\begin{proof}
A cut that keeps $B$ together inherits at least two edges from $H$.
A cut splitting $B$ contains at least one edge of $B$.
If there is only one, it is a bridge separating attachments, and the two attachments are also joined through $H-v$.
Finally, each component of $H-v$ needs at least two edges to $v$.
\end{proof}

\begin{proof}[Proof of \cref{prop:glue}]
Fix two solutions agreeing on $D$.
The retained graph inside either shore is connected by \cref{lem:expand} applied to the contracted vertex.
Each of its bridges separates attachments, since otherwise it would remain a bridge in the solution of the contraction.
The expansion lemma now gives the first assertion.

Each solution retains at least two edges of $D$.
Thus the possible patterns are $D$ itself and $D\setminus\{e\}$ for $e\in D\cap J$.
Under the prescribed averages the latter patterns each have probability $1/3$, leaving probability $1-\card{D\cap J}/3$ for $D$.
For each pattern, split the weights on the two sides into matching portions and glue the corresponding solutions.
This preserves both averages and hence gives $b(x)$.

The algorithm in \cref{sec:batch} also uses the affine form of this gluing.
Fix, on the first side, a solution for each possible omission $e$ and denote its vector of internal edges by $a_e$.
Use $a_0$ when all edges of $D$ survive.
Given a solution $z$ of the other contraction, the vector to insert is
\begin{equation}\label{eq:glue}
 a_0+\sum_{e\in D\cap J}(1-z_e)(a_e-a_0).
\end{equation}
All these patterns have positive prescribed probability, since feasibility gives $\card{D\cap J}\leq2$.
Consequently, fixing one solution on the first side for each pattern gives an integral affine lift from the other side.
\end{proof}

\section{A graph of degrees four and five}\label{sec:degrees}

Fix an instance $(G,x^0)$ of \cref{prop:local}.
We choose the split in a graph $Q$ of degrees four and five, then apply it to the cubic graph $G$.

\subsection{Stars, triangles and squares}\label{sec:pieces}

The graph is simple and triangle-free, since parallel edges or a triangle would give a nontrivial cut of size at most three.
For values in $\{1/2,1\}$, feasibility on $G$ is equivalent to the integral edges meeting every vertex, since only the singleton cuts have size less than four.
Take an inclusion-minimal edge cover $I\subseteq I(x^0)$.
Set $x_e=1$ on $I$ and $x_e=1/2$ elsewhere.
We may restore every edge of $I(x^0)\setminus I$ in every output at the end.

Each edge of $I$ has an endpoint of degree one in $I$, by minimality.
Hence the components of $I$ are stars.
Call a one-edge star a \emph{base} and count both its endpoints as leaves.
There are at least two stars and no half-edge is internal to one.
Construct $Q$ as follows, calling its vertices \emph{nodes}.
\begin{itemize}
\item Contract each base to a node of degree four and each two-edge star to a node of degree five.
\item For a three-edge star, remove its center and join its three leaves in a triangle.
Call its vertices \emph{triangle nodes}. Each has degree four.
\end{itemize}
Only the newly added edges are auxiliary. Each \emph{real} edge represents a half-edge of $G$.
Lift a cut of $Q$ to $2x$ by putting each removed center with the majority of its leaves.
A split triangle and the corresponding doubled star each contribute two, so cut sizes agree and $Q$ is 4-edge-connected.
No nontrivial four-edge cut splits an auxiliary triangle, since its lift would contain a doubled edge and have size at most three in $G$.

\paragraph{Parallel edges.}
While $Q$ has at least three nodes, group any two bases joined by two real edges into a single node.
Three joining edges would violate 4-edge-connectivity.
The two edges meet distinct ends of each base by triangle-freeness, so the new node represents an alternating \emph{square} in $G$.
It has degree four, with a different edge leaving at each corner.
Grouping is a contraction in $Q$ and changes neither $G$ nor $x$.
Call the nodes representing bases and squares \emph{ordinary}.
The real edges incident with a node are its \emph{ports}.

\begin{lemma}[Two links, proof in \cref{sec:links}]\label[lemma]{lem:links}
Suppose $Q$ has at least three nodes and two ordinary nodes joined by two edges, at least one of them representing a square.
Then two equally weighted integral affine lifts from one smaller feasible cubic instance give~\eqref{eq:local} for $(G,x)$.
\end{lemma}

Suppose \cref{lem:links} does not apply. For $\card{V(Q)}\ge3$, no two degree-four nodes are joined twice.
This holds for ordinary nodes by construction.
Simplicity and triangle-freeness exclude parallel edges from a triangle node to a base or another triangle node.
Two ports to a square are impossible as well.
A four-edge cut in $G$ with at least four vertices on each side is a matching, since moving a vertex with two cut edges would give a nontrivial cut of size at most three.
Here the exterior contains the whole three-edge star.

\subsection{Where to split}\label{sec:shore}

Choose an inclusion-minimal shore $S$ of a nontrivial cut of size four in $Q$.
If there is no such cut, set $S=V(Q)$.
Every auxiliary triangle stays together, so $S$ also denotes the corresponding vertices in $G$, including the centers.
An edge is \emph{internal} if both ends lie in $S$.

\begin{lemma}[Small cuts]\label[lemma]{lem:shore}
\begin{enumerate}[label=\textup{(\roman*)}]
\item No internal edge belongs to a nontrivial four-edge cut of $Q$.
If $S$ is proper, each degree-four node in $S$ has at most one edge leaving $S$.
\item A four-edge cut of $2x$ containing an internal real edge isolates a vertex of $G$ or has a shore contained in a single ordinary node.
\item If $S$ is proper and all its nodes have degree four, no five-edge cut of $2x$ contains two internal real edges.
\end{enumerate}
\end{lemma}
\begin{proof}
In either graph suppose $d(R)=4$ and $Y$ crosses $R$.
If $d(Y)=4$, or $d(Y)=5$ and the vertices of $R$ have even degree, then
\begin{equation}\label{eq:corners}
 d(R\cap Y)=d(R\setminus Y)=4,\qquad d(R\cap Y,R\setminus Y)=2.
\end{equation}
Indeed, submodularity bounds each of the first two degrees by $d(Y)$, using $Y$ and its complement.
Both are at least four, and parity excludes five in the second case.
Their sum counts the boundary of $R$ once and the edges between the two parts twice.

For (i), assume $S$ is proper.
By minimality, a nontrivial four-edge cut separating two nodes of $S$ must cross $S$.
By~\eqref{eq:corners} both parts of $S$ are then singletons of degree four joined twice, which we excluded.
Likewise, removing a degree-four node with at least two edges leaving $S$ would leave a nonempty shore of degree at most four.
It would be a singleton, giving the same contradiction.

For (ii), a cut containing a doubled edge has size at most three in $G$ and isolates a vertex.
Otherwise all stars stay together.
If all squares also stay together, the cut projects to $Q$ and (i) forces a singleton node.
It must be ordinary, since an auxiliary triangle stays together.

Suppose a square $B$ splits and neither shore is contained in $B$.
Apply~\eqref{eq:corners} to the exterior $R$ of $B$ in $2x$.
Exactly two cut edges lie in $R$ and at least two in $B$, so no port of $B$ crosses.
The specified real edge therefore lies in $R$, and no second square can split, as it would need two further edges in $R$.
Both parts of $R$ therefore give four-edge cuts in $Q$.
Each has two edges to $B$ and contains one end of the specified edge.
By (i) each would have to be a singleton, again giving degree-four nodes joined twice.

For (iii), every vertex of $S$ has even degree in $2x$. A five-edge cut containing two internal real edges splits $S$ and, by parity, its exterior.
By~\eqref{eq:corners} only these two edges cross within $S$, so no star or square splits there.
Both parts give smaller four-edge shores in $Q$, again forcing a double edge between singleton nodes of degree four.
\end{proof}

\section{Splitting off along an auxiliary circuit}\label{sec:split}

Directing an internal real edge $e$ from $u$ to $v$ assigns a decrease of $1/3$ on $e$ to its tail $u$.
At $u$ we spend this decrease on a promotion when necessary.
At the head $v$ we decide whether to delete $e$ outright or restore it with probability $1/3$ in a split.

\subsection{Pairing the exchanges}\label{sec:circuit}

Partition the ports at each node of $S$ as follows.
\begin{itemize}
\item At a star, pair the two ports at each leaf. This includes the two ends of a base and the leaves represented by triangle nodes. The port at the center of a two-edge star is a singleton.
\item At a square the two ports at the ends of the same internal half-edge form a \emph{class}.
Pair the ports across the two classes by either bijection.
\end{itemize}
Thus an ordinary node has two pairs, a degree-five node two pairs and a singleton, and a triangle node just one pair.
We call two ports at an ordinary node \emph{exchangeable} if they meet at the same end of a base or belong to different classes of a square.

For an internal pair $e=uv,f=uw$ at $u$, direct both edges out of $u$.
Deleting $e$ and promoting $f$ gives one exchange at $u$. Deleting $f$ and promoting $e$ gives its reverse. This leaves only the heads $v,w$ to handle.
Thus we put an edge \emph{between the heads} in a new multigraph $F$, allowing loops (\cref{fig:circuit}).

At an ordinary node we want to handle two arrivals together. We separate the pairs unless \cref{lem:shore}(iii) lets us delete two edges at once. At a larger star, each arrival can be handled on its own.
Assign each port $e$ at $v\in S$ to a vertex $\tau(v,e)$ of $F$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $S$ is proper and all its nodes have degree four, use one vertex for each ordinary node $v$, common to its four ports. Otherwise use one vertex per pair at each ordinary node.
\item If present, the degree-five and triangle nodes share a single vertex $*$ for all their ports.
\end{enumerate}
For each pair $e=uv,f=uw$ at $u$ with both edges internal, join $\tau(v,e)$ to $\tau(w,f)$ in $F$.
For an internal singleton $e=uv$ at $u$, join $\tau(v,e)$ to $*$, directing $e$ away from $u$.
Record the directed edges on the resulting edge of $F$.
The same real edge can occur in both directions, once from each end.

\begin{lemma}\label[lemma]{lem:circuit}
The graph $F$ contains a circuit, possibly a loop or two parallel edges.
\end{lemma}
\begin{proof}
Let $r,s,t$ count the ordinary nodes, degree-five nodes and triangle nodes in $S$, respectively, and put $p=d_Q(S)\in\{0,4\}$.
Here $s$ is even by the degree sum and $t$ is a multiple of three.
Each edge leaving $S$ spoils at most one pair or singleton, so
\[
                   \card{E(F)}\geq 2r+3s+t-p.
\]
If $p=0$ or $s>0$, this is at least $\card{V(F)}=2r+\mathbf 1_{\{s+t>0\}}$, since $s\neq1$.

Otherwise $p=4$ and $s=0$.
Every node of $S$ has at least three distinct neighbors in $S$ by \cref{lem:shore}(i) and the exclusion of double edges.
Thus $r+t\geq4$.
Now $F$ has $r+\mathbf 1_{\{t>0\}}$ vertices and at least $r+(r+t-4)$ edges.
This suffices unless $r+t=4$ and $t>0$, that is, $r=1,t=3$.
Then at least one pair at the unique ordinary node is internal, and both edges of that pair end at triangle nodes, giving a loop at $*$.
In all other cases $\card{E(F)}\geq\card{V(F)}$, so $F$ cannot be a forest.
\end{proof}

\subsection{The recursive step}\label{sec:inverse}

\begin{lemma}[Averaged splitting-off]\label[lemma]{lem:split}
After the reductions of \cref{sec:degrees}, any circuit $C$ of $F$ specifies $1\leq k\leq 2\card{E(C)}$ branches.
Each gives a smaller feasible half-integral cubic instance or a constant solution.
There are six integral affine lifts $M_{ij}$ per branch, allowing repetitions, such that
\begin{equation}\label{eq:averaged}
       \frac1{6k}\sum_{i=1}^k\sum_{j=1}^6 M_{ij}(b(x_i))=b(x).
\end{equation}
The branches and lifts can be found in polynomial time.
\end{lemma}
\begin{proof}
\emph{Choosing the branches.}
Take the directed edges recorded on $C$.
Mark each tail, recording the other port of its pair as its partner, if it has one.
Each mark saves $1/3$.

At each vertex of $C$ other than $*$ we have two arrivals $a,c$ at the same ordinary node $v$.
The ports are distinct since each directed edge occurs at most once.
Start every branch from a fresh copy of $(G,x)$.
\begin{itemize}
\item If $a,c$ are exchangeable, delete $a$ in one branch and $c$ in another.
Mark the head in each branch as well, using the other arrival as its partner.
\item Otherwise delete $a,c$ together in one branch and split off at $v$.
Leave their heads unmarked.
This requires $S$ proper with all degrees four. Otherwise the two arrivals would form a chosen pair.
\end{itemize}
At $*$ process each arrival separately, ignoring the extra end used to complete a singleton.
For an arrival at a leaf, delete the edge and split off at that leaf, leaving the head unmarked.
For an arrival at a star center, delete the edge and mark the head too, without a partner.

We obtain at least one branch and at most $2\card{E(C)}$.
Across the branches, \emph{each mark with a partner has its reverse}.
At tails this follows from the construction of $F$.
At heads it follows from the two branches for exchangeable arrivals.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}
  \coordinate (A) at (-1.35,0); \coordinate (B) at (1.35,0);
  \coordinate (C) at (0,1); \coordinate (D) at (0,-1);
  \draw[black!50] (A)--(B) (C)--(D);
  \draw[black!50] (A)--(-1.94,0) (B)--(1.94,0) (C)--(0,1.46) (D)--(0,-1.46);
  \foreach \u in {C,D}{
    \foreach \v in {A,B}{
      \draw[used,-stealth,shorten <=8pt,shorten >=9pt] (\u)--(\v);
    }
  }
  \foreach \p/\name in {A/A,B/B,C/U,D/V}
     \node[circle,draw,fill=white,minimum size=16pt,inner sep=0pt] at (\p) {$\name$};
 \end{scope}
 \begin{scope}[xshift=4.1cm]
   \draw[used] (-.94,0) to[bend left=48] node[above] {via $U$} (.94,0);
   \draw[used] (-.94,0) to[bend right=48] node[below] {via $V$} (.94,0);
   \foreach \x/\p in {-.94/A,.94/B}
     \node[circle,draw,fill=white,minimum size=16pt,inner sep=0pt] at (\x,0) {$\p$};
 \end{scope}
 \node[inner sep=0pt] at (9.01,0) {
 \begin{tabular}{@{}lrrrr@{}}
 \toprule
 Branch & $AU$ & $AV$ & $BU$ & $BV$\\
 \midrule
 Delete $AU$ & $-2$ & $1$ & $1$ & $0$\\
 Delete $AV$ & $1$ & $-2$ & $0$ & $1$\\
 Split at $B$ & $1$ & $1$ & $-1$ & $-1$\\
 \bottomrule
 \end{tabular}};
\end{tikzpicture}
\caption{Four bases in a proper shore, each with one port leaving it.
The pairs at $U,V$ pointing to $A,B$ give parallel edges of $F$ (middle).
The arrivals at $A$ meet at the same end of its base, those at $B$ at opposite ends.
The table gives the changes in units of $1/3$. Every column sums to zero.}
\label{fig:circuit}
\end{figure}

\noindent\emph{The split.}
First delete the specified edge or edges.
At every marked end with partner $f$, promote $f$ to value one.
If the mark is at a square, also contract that square, which now has three ports.
A center with no partner needs no change.

If both ends were marked, the deleted edge stays out, and only suppression remains.
In a split, replace the part at the unmarked end or ends by one half-edge $X$.
There are two paths $P_0,P_1$ through that part, both spanning it and containing its integral edges.
The ends of $P_1$ are the ends of $X$.
The deleted edges belong to $P_0$.
The inverse rule is the same in every split, with $z_X$ the indicator of $X$ in the smaller solution.
\begin{equation}\label{eq:split}
 \begin{array}{c|l}
 z_X=1 & \text{replace $X$ by $P_1$},\\
 z_X=0 & \text{add $P_0$ between its two old endpoints}.
 \end{array}
\end{equation}
The paths are determined as follows.
\begin{itemize}
\item At a leaf $A$ of a larger star with center $D$, let $a$ be the deleted port and $b$ the other port.
Take $P_0=(DA,a)$ and $P_1=(DA,b)$, starting at $D$.
Equivalently, contract $DA$ after deleting $a$ and rename $b$ as $X$.
\item At an ordinary node let $a,c$ be the arrivals and $b,d$ the two remaining ports.
Use $a,c$ for $P_0$ and $b,d$ for $P_1$.
At a base $a,c$ meet opposite endpoints, as do $b,d$, so both paths use the base.
At a square $a,c$ belong to the same class.
Each path follows the three sides of the square complementary to the internal half-edge of its own class (\cref{fig:shortcut}).
\end{itemize}

In an ordinary split all four neighbors in $Q$ are distinct. The internal neighbors have degree four, double edges between such nodes are excluded and at most one port leaves $S$.
Thus the two marks lie at distinct nodes and neither promotion affects $b,d$.
In a leaf split $a,b$ go to distinct vertices outside the star.
They cannot both go to the same square by the matching property of its boundary. Its exterior has even order and contains a star on at least three vertices.
Thus $b$ is never promoted.
In both cases $X$ has distinct ends and stays a half-edge.
Finish each branch by suppressing all degree-two vertices.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \k/\titletext in {0/Ports,1/Splitting-off,2/$X$ retained,3/$X$ omitted}{
  \begin{scope}[xshift=\k*3.49cm]
   \node at (0,1.38) {\titletext};
   \foreach \r in {0,1}{
    \begin{scope}[yshift=-\r*2.45cm]
     \coordinate (a) at (-1.18,.78);
     \coordinate (b) at (-1.18,-.78);
     \coordinate (c) at (1.18,.78);
     \coordinate (d) at (1.18,-.78);
     \coordinate (A) at (-.49,\r*.48);
     \coordinate (B) at (-.49,-\r*.48);
     \coordinate (C) at (.49,\r*.48);
     \coordinate (D) at (.49,-\r*.48);
     \ifnum\k=1
      \draw[halfedge,accent] (b)--node[above] {$X$} (d);
     \else
      \ifnum\r=0
       \draw[fixed] (A)--(C);
      \else
       \draw[fixed] (A)--(B) (C)--(D);
       \ifnum\k=0
        \draw[halfedge] (A)--node[above] {$h$} (C) (B)--node[below] {$h'$} (D);
       \fi
       \ifnum\k=2 \draw[used] (A)--(C); \fi
       \ifnum\k=3 \draw[used] (B)--(D); \fi
      \fi
      \ifnum\k=0
       \draw[halfedge] (a)--node[above,sloped] {$a$} (A)
                     (c)--node[above,sloped] {$c$} (C)
                     (b)--node[below,sloped] {$b$} (B)
                     (d)--node[below,sloped] {$d$} (D);
      \fi
      \ifnum\k=2 \draw[used] (b)--(B) (d)--(D); \fi
      \ifnum\k=3 \draw[used] (a)--(A) (c)--(C); \fi
      \foreach \p in {A,B,C,D} \node[vertex] at (\p) {};
     \fi
     \foreach \p in {a,b,c,d} \node[vertex] at (\p) {};
    \end{scope}
   }
  \end{scope}
 }
\end{tikzpicture}
\caption{A base (top) and a square (bottom). Thick edges are integral and dashed edges are half-edges. Each path in the square uses the half-edge opposite its two ports.}
\label{fig:shortcut}
\end{figure}

\noindent\emph{Lifting a solution.}
Undo the suppressions, writing $z$ for the resulting vector.
Expand each marked square as follows. Write its classes as $\{e,k\},\{f,l\}$ with $e$ deleted and $f$ promoted.
Keep the two integral edges.
For the two internal half-edges $h_e,h_f$ of these classes use indicators
\begin{equation}\label{eq:inside}
                         (1,\,1-z_l).
\end{equation}
The square is a circuit or a spanning path with both ends attached, since $f$ survives.
Thus \cref{lem:expand} applies at the contracted vertex of degree at most three.
Finally, in a split branch apply~\eqref{eq:split}. Both subdivision and adding a path preserve 2-edge-connectivity.
All integral edges are present and each output indicator is constant, a coordinate, or its complement.

\smallskip
\noindent\emph{Feasibility.}
Lift any cut before suppression back to $2x$, keeping contracted sets together.
In a split put the removed part on the side of one endpoint of $X$, using the center $D$ for a leaf split.
The path $P_1$ then contributes exactly what $X$ did.
The only losses are the deleted real edges crossing the cut, one unit each.
Every distinct promotion crossing the cut restores a unit.

A deficiency therefore requires a four-edge cut losing an edge, or a five-edge cut losing two.
Two deletions occur only in an ordinary split, where \cref{lem:shore}(iii) excludes the latter possibility.
In the former, \cref{lem:shore}(ii) leaves only a singleton vertex or a shore inside an ordinary node.

A singleton of degree four in $2x$ has just one integral edge.
A deletion crossing it is marked there, since the unmarked ends were placed with another vertex.
The singleton cannot be in a square, which would have been contracted or removed.
Thus it is a leaf, and the other port is promoted.
A nonsingleton shore inside an ordinary node must be the entire node, since any square incident with a deletion was kept together.
It cannot isolate the node removed by a split, which was placed with an exterior endpoint of $X$.
Only one deletion meets the isolated node, since the tails in an ordinary split are distinct nodes.
The promotion there crosses the cut as well.
This proves feasibility.

Every remaining vertex has degree two or three.
A contracted marked square has degree three, as does the center after a leaf split.
A deletion with both ends marked either contracts a square or creates a degree-two vertex, and a split removes vertices directly.
Suppression therefore gives the claimed decrease.

\smallskip
\noindent\emph{Averaging.}
Let $M_i$ be the lift just constructed and $y_i=M_i(b(x_i))$, using the constant output for an integral circuit.
All coordinates of $3y_i$ lie in $\{0,1,2,3\}$ by the indicator formulas above.
For a mark at $v$ on $e$ with partner $f$ put
\[
 L_v(e,f)=\chi^f-\chi^e+
 \begin{cases}
    \chi^{h_e}-\chi^{h_f} & \text{if $v$ is a square},\\
    0 & \text{otherwise}.
 \end{cases}
\]
We claim that, summing over marks with partners in this branch,
\begin{equation}\label{eq:exchange}
                    3(y_i-b(x))\leq \sum L_v(e,f)
                    \qquad\text{coordinatewise}.
\end{equation}
A deleted edge stays out if both its ends are marked.
With one mark it has indicator $1-z_X$ and coefficient $1/3$.
In either case it saves exactly one unit of $1/3$ per mark.
A promotion costs one unit, even if two marks promote the same edge.
A mark without a partner only saves a unit.
The ports represented by $X$ keep coefficient $2/3$.
At a square removed by a split, the two internal half-edges have indicators $z_X,1-z_X$, so neither coefficient increases.

At a marked square, $l$ has coefficient at least $2/3$, even if the other mark promotes it.
Thus~\eqref{eq:inside} gives coefficients at most $(1,1/3)$.
This accounts for the term $\chi^{h_e}-\chi^{h_f}$ in~\eqref{eq:exchange}.
All remaining coordinates are unchanged, proving~\eqref{eq:exchange}.

Now sum over the branches.
Since $L_v(e,f)+L_v(f,e)=0$, every reverse pair cancels, on the ports and inside the squares.
Hence $\sum_i y_i\leq k b(x)$.

\smallskip
\noindent\emph{Exact equality.}
Make six copies of each $M_i$.
For each edge $e$, distribute its deficit in units of $1/3$ among the branches as integers $d_i$ satisfying
\[
 \sum_i d_i=3\Bigl(k b(x)_e-\sum_i y_i(e)\Bigr),
 \qquad 0\le d_i\le g_i\coloneqq 3(1-y_i(e)).
\]
The deficit is a nonnegative integer and the total capacity suffices since $b(x)_e\leq1$.
Fill the capacities in any order.
If $g_i>0$, force $e$ into the output of $6d_i/g_i$ of the six copies of $M_i$.
This is an integer since $g_i\in\{1,2,3\}$.
The mean of the copies gains $d_i/3$ on $e$.
Use the same six copies for every edge, since setting a coordinate to one preserves the others, affinity and 2-edge-connectivity.
This proves~\eqref{eq:averaged} in polynomial time.
\end{proof}

\begin{proof}[Proof of \cref{prop:local}]
Construct $Q$ as in \cref{sec:pieces}.
Use the two lifts of \cref{lem:links} when it applies.
Otherwise choose $S$, construct $F$ and apply \cref{lem:split} to any circuit given by \cref{lem:circuit}.
Either way the lifts have equal weights and their average is $b(x)$.
Set the coordinates of $I(x^0)\setminus I$ to one in every output to obtain $b(x^0)$.
Enumerating sets of four edges suffices to find $S$, and $F$ has linear size.
Thus the construction takes polynomial time and uses $O(\card E)$ lifts.
\end{proof}

\section{The two-link reduction}\label{sec:links}

\begin{proof}[Proof of \cref{lem:links}]
Write $L$ for the square, $R$ for the other piece, and $f,g$ for their two links.
Let $a,b$ be the other ports of $L$, and $c,d$ those of $R$.
If $R$ is a base, the two links meet different ends of $R$ by the matching property of the cut around $L$.
Indeed, the exterior contains $R$ and at least one more piece.

Replace $L,R$ and the links by a base $uv$, with $a,b$ at $u$ and $c,d$ at $v$, as in \cref{fig:pairs}.
This smaller cubic graph is feasible.
Cuts keeping $u,v$ together retain their value.
A cut separating them contains the integral edge $uv$ and, if all exterior vertices are on one side, two ports.
Otherwise it splits the exterior into nonempty sets $U,W$.
The four ports have total value two, so
\[
 2x(\delta(U,W))=x(\delta(U))+x(\delta(W))-2\geq 2 .
\]

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.96cm,y=1cm,font=\small]
 \begin{scope}
  \draw[fixed] (-.49,.54)--(-.49,-.54) (.49,.54)--(.49,-.54);
  \foreach \y/\leftname/\rightname in {.54/a/c,-.54/b/d}{
   \draw[halfedge] (-1.21,\y)--(1.21,\y);
   \node[left,inner sep=2pt] at (-1.21,\y) {$\leftname$};
   \node[right,inner sep=2pt] at (1.21,\y) {$\rightname$};
   \foreach \x in {-.49,.49} \node[vertex] at (\x,\y) {};
  }
  \node at (0,-1.13) {(a) A square};
 \end{scope}
 \foreach \k/\offset in {0/4.05,1/12.33}{
  \begin{scope}[xshift=\offset cm]
   \draw[fixed] (1.07,.54)--(1.07,-.54);
   \ifnum\k=0
    \draw[halfedge] (-1.07,.54)--(-1.07,-.54) (-.05,.54)--(-.05,-.54);
    \node at (0,-1.13) {(b) Two links};
   \else
    \node at (0,-1.13) {(d) A lift};
   \fi
   \foreach \y/\leftname/\rightname/\linkname in {.54/a/c/f,-.54/b/d/g}{
     \draw[fixed] (-1.07,\y)--(-.05,\y);
     \ifnum\k=0
      \draw[halfedge] (-1.73,\y)--(-1.07,\y) (-.05,\y)--(1.07,\y) (1.07,\y)--(1.73,\y);
     \else
      \draw[used] (-1.73,\y)--(-1.07,\y) (-.05,\y)--(1.07,\y);
      \ifdim\y pt<0pt \draw[used] (1.07,\y)--(1.73,\y); \fi
     \fi
     \node[left,inner sep=2pt] at (-1.73,\y) {$\leftname$};
     \ifnum\k=0
      \node[right,inner sep=2pt] at (1.73,\y) {$\rightname$};
     \else
      \ifdim\y pt<0pt \node[right,inner sep=2pt] at (1.73,\y) {$\rightname$}; \fi
     \fi
     \node at (.51,.53*\y) {$\linkname$};
     \foreach \x in {-1.07,-.05,1.07} \node[vertex] at (\x,\y) {};
   }
  \end{scope}
 }
 \begin{scope}[xshift=8.18cm]
  \draw[fixed] (-.5,0)--(.5,0);
  \foreach \y/\leftname/\rightname in {.54/a/c,-.54/b/d}{
   \draw[halfedge] (-1.21,\y)--(-.5,0) (.5,0)--(1.21,\y);
   \node[left,inner sep=2pt] at (-1.21,\y) {$\leftname$};
   \node[right,inner sep=2pt] at (1.21,\y) {$\rightname$};
  }
  \node[vertex,label=below:$u$] at (-.5,0) {};
  \node[vertex,label=below:$v$] at (.5,0) {};
  \node at (0,-1.13) {(c) Replacement};
 \end{scope}
\end{tikzpicture}
\caption{The square in (a) has classes $\{a,c\}$ and $\{b,d\}$. In (b) it is joined to a base by $f,g$. Replace (b) by (c). With $c$ missing, $a,b,d$ present and $p=f$, the lift (d) omits both internal half-edges.}
\label{fig:pairs}
\end{figure}

Every smaller solution retains at least one port from each of $\{a,b\}$ and $\{c,d\}$.
Choose $p$ uniformly from $f,g$ and always retain the other link $q$.
Omit $p$ exactly when a designated port of $R$ survives.
For a base designate the port meeting $p$, and for a square designate $c$.
Each link is omitted with probability $(1/2)(2/3)=1/3$.
If both links survive, exactly one of $c,d$ survives.

Keep all integral edges. At each square proceed according to its two classes of ports.
\begin{itemize}
\item If the links form a class, omit each internal half-edge exactly when both ports in its class survive.
At least one port per class survives, so for indicators $s,t$ the omission indicator is $s+t-1$, with average $1/3$.
\item Otherwise only the internal half-edge in the class of $q$ is eligible for omission.
Omit it exactly when the other port in its class survives.
Each internal half-edge is eligible for one choice of $q$, so its omission probability is $(1/2)(2/3)=1/3$.
\end{itemize}
For fixed $p$ these rules are integral affine in the four outer indicators.

A base has an attachment at each endpoint.
A connected square is a circuit or a spanning path with attachments at both ends.
The only disconnected case is a square with both internal half-edges omitted, in which case all four ports survive and each integral edge joins an outer port to a link.

If one link survives, use it for $uv$ and expand both ends by \cref{lem:expand}.
If both survive, first expand $u$.
For connected $L$, double $uv$ and apply \cref{lem:expand} at $u$, observing that deleting $u$ still leaves a connected graph.
For disconnected $L$, contract $uv$ and subdivide $a,b$ into paths to $v$ through the two integral edges and their links, as in \cref{fig:pairs}(d).
Both operations preserve 2-edge-connectivity.
Now $v$ has degree three, since exactly one of $c,d$ survives.
Thus $R$ is connected and \cref{lem:expand} applies at $v$.
\end{proof}

\section{Constructing the convex combination}\label{sec:batch}

By Carath\'eodory's theorem, polynomially many subgraphs suffice for the final combination.
To avoid solving exponentially many instances, the algorithm uses the affine lifts to apply the theorem to unfinished instances.

\begin{proof}[Proof of \cref{prop:batch}]
Give a cubic graph of order $n$ size $\max\{1,n-2\}$.
A reduction in \cref{prop:local} decreases the size or finishes the instance.
A split along a small cut gives sizes $s\leq\ell$ satisfying
\begin{equation}\label{eq:sizes}
                         s+\ell\leq m,
\end{equation}
where $m$ is the parent size.
For a cut of size three, one contracted vertex is added to each shore.
For a cut of size two both contracted vertices are suppressed.
Graphs of order two are finished immediately.

\subsection{Shortening a list of unfinished instances}

Consider a list of instances $(G_i,x_i)$ with positive masses $\lambda_i$ and integral affine maps $M_i$ into a common space $\R^k$.
An entry represents the contribution $\lambda_i M_i(b(x_i))$.
The task is to return solutions, each tagged by its input instance, with nonnegative masses $\mu_{i,H}$ satisfying
\begin{equation}\label{eq:batch}
 \sum_{i,H}\mu_{i,H}M_i(\chi^H)
   =\sum_i\lambda_i M_i(b(x_i)).
\end{equation}
Initially there is a single cubic instance of mass one and $M(z)=(1,z)$.
The first coordinate preserves total mass.

Each entry stores the rule for lifting its eventual solution back to its input instance.
Compose the map with this rule.
A finished entry has a constant map and an actual solution.
At any stage, a sublist can be shortened to at most $k$ entries while preserving its contribution.
Indeed, take its vectors $M_i(b(x_i))$ as columns and find a basic nonnegative solution with their current weighted sum as right-hand side.
The bound follows from \cref{sec:combinations}.
In particular, replace one entry by the list of \cref{prop:local}, multiplying masses and composing lifts.
By~\eqref{eq:local} the sum is unchanged, so the new list can again be shortened.

\subsection{Gluing several pairs of instances in one call}

Shortening a list preserves its total contribution but may redistribute weight among its entries.
To allow gluing, additional coordinates record the weight of each cut pattern separately for each entry.

Suppose a sublist of at most $k$ entries is about to split along small cuts $D_i$.
For each entry write
\[
 M_i(z)=a_i+B_i z_{\rm small}+C_i z_{\rm large},
\]
where the smaller vector contains just the edges internal to the smaller shore and the larger vector includes the cut coordinates.
All integral edges have constant indicator one.

Make one recursive call for all smaller sides with their current masses.
For entry $i$, use $B_i z_{\rm small}$ in the first $k$ coordinates and add private coordinates for the patterns on $D_i$,
\begin{equation}\label{eq:patterns}
 1-z_e\quad(e\in D_i\cap J(x_i)),\qquad
 1-\sum_{e\in D_i\cap J(x_i)}(1-z_e).
\end{equation}
All other entries have zero in these coordinates.
The last indicator is one when the entire cut survives.
There are at most three private coordinates per entry, so the new dimension is at most $4k$.
By~\eqref{eq:batch} the call preserves the total contribution of the smaller shores and, separately for each $i$, the mass of each pattern on $D_i$.

For each $i$ and each pattern choose a smaller-side solution according to the conditional distribution returned by the call.
Take the product of these distributions over the at most three patterns of this one entry.
Each choice specifies the vectors in~\eqref{eq:glue} and hence a deterministic integral affine lift from the larger side.
Give this lift the mass of entry $i$ times the probability of the choice.
There are polynomially many choices, since the product has at most three factors and the returned list can itself be shortened.

To see why this works, fix a pattern of probability $p$ on $D_i$.
The returned mass for this pattern is $\lambda_i p$ by~\eqref{eq:patterns}.
Evaluating the new lifts at the larger side's prescribed average uses the selected vector for this pattern with exactly that mass, distributed according to the same conditional probabilities.
Summing over the patterns and entries reproduces the first $k$ coordinates returned by the call.
The constant and larger-side contributions are unchanged since the lifts for entry $i$ still have total mass $\lambda_i$.
This proves~\eqref{eq:batch} for the replacement.
Only the larger instances remain to be solved.

\subsection{Scheduling and running time}

A split of an entry of size $m$ can wait until just before its larger child of size $\ell$ is processed.
This allows a single call to handle several splits.

Round the largest input size up to a power of two $N$.
Bisect the interval of integers $[N]$ recursively down to singletons.
At a leaf process all current entries of that size, shortening the list first.
Perform reductions immediately, placing the resulting entries at their smaller sizes.
For each split, put the entry on a waiting list at the smallest interval containing both $m$ and $\ell$.
At an internal interval, process the upper half first, perform all splits on its waiting list together, and then process the lower half.
Every parent of such a split belongs to the upper half and every larger child to the lower half.
Shorten each waiting list before the simultaneous split and the resulting list afterwards.
Shorten finished lists as well.

A traversal of an interval of length $L$ has at most three children, the two half-intervals and the recursive call for the smaller sides.
By~\eqref{eq:sizes}, $s\leq m-\ell<L$, so this call starts on an interval of length at most $L$.
At the root of a call even the third child has length at most $L/2$, since $s\leq m/2\leq L/2$.
Thus every two levels halve the interval length.
The computation has bounded branching and logarithmic depth.
Its size is polynomial, as is the dimension, which increases by a factor of at most four per recursive call.
Each shortened list has at most $k$ entries in dimension $k$, and each expansion has polynomial size. Hence each traversal processes polynomially many entries.

\paragraph{Encoding lengths.}
The elementary lifts have bounded integral coefficients.
Their compositions have polynomial bit length, since the dimensions and the number of substitutions on any branch are polynomial.
In a gluing, the conditional choices enter the maps only through characteristic vectors.
In particular, each column used for shortening has denominator dividing three.

Keep a common denominator for the current masses.
After an expansion, shorten the expanded sublist using its \emph{incoming} total contribution as the right-hand side.
After clearing the factor three, Cramer's rule shows that the common denominator need only be multiplied by a determinant of polynomial bit length.
The same determinant bound on the inverse of a basis bounds the increase in the bit length of the numerators by a polynomial.
A recursive call receives unnormalized masses.
Its conditional probabilities and their products of at most three factors are needed only temporarily, since the next shortening uses the contribution from before the call.
Thus bit lengths remain polynomial throughout.
All linear programs have explicit polynomial size.
Keeping the lifts with the entries recovers the actual subgraphs.
\end{proof}

\section{Applications}\label{sec:applications}

\subsection{A coefficient of \texorpdfstring{$7/9$}{7/9} in 3-edge-connected graphs}

Haddadan and Newman~\cite{HN} ask how small a uniform coefficient can be achieved by a polynomial-time construction of a convex combination of 2-edge-connected spanning subgraphs of a 3-edge-connected graph.
Their Theorem~1.1 gives $7/8$.
For cubic graphs, Legault~\cite[Theorem~1]{Legault} proved the existence of a convex combination with coefficient $7/9$.
The reduction of Boyd and Legault~\cite[Lemma~2.2]{BL} extends this existence result to all 3-edge-connected graphs.
The following corollary gives a polynomial-time construction at the same coefficient.

\begin{corollary}\label[corollary]{cor:seven}
Given a 3-edge-connected graph $G=(V,E)$, one can find in polynomial time a convex combination of 2-edge-connected spanning subgraphs of $G$ with average $\tfrac79\chi^E$.
In particular, if $G$ is cubic, one can find such a subgraph with at most $7\card V/6$ edges.
\end{corollary}
\begin{proof}
For cubic graphs, Haddadan and Newman~\cite[proof of Theorem~3.1]{HN} average over cycle covers, or equivalently over their complementary perfect matchings.
In general graphs, $T$-joins play the role of these matchings.

It suffices to choose a set $F$ meeting every cut of size three, with each edge in $F$ with probability at most $1/3$.
Indeed, for each choice of $F$, the vector
\[
              x^F\coloneqq \tfrac12\chi^E+\tfrac12\chi^F
\]
belongs to $\PEC(G)$.
Applying \cref{th:main} conditionally on $F$ gives overall coefficient
\[
             \tfrac23+\tfrac13\Pr(e\in F)\leq\tfrac79
\]
for each edge $e$.

To obtain $F$, let $T$ be the set of odd-degree vertices of $G$.
A $T$-join is an edge set whose odd-degree vertices are precisely $T$.
For every $T$-join $F$ and $U\subseteq V$,
\[
 \card{F\cap\delta(U)}\equiv\card{T\cap U}\equiv d_G(U)\pmod 2.
\]
Thus $F$ meets every odd cut.
If $T$ is empty, take $F=\varnothing$.
Otherwise every $T$-cut, that is, every cut with $\card{T\cap U}$ odd, has size at least three.
By the fractional packing theorem for $T$-joins and Barahona's algorithm~\cite{Barahona}, one can find in polynomial time a fractional packing of $T$-joins of total weight at least three with unit edge capacities.
Normalizing these weights gives the required distribution.

Finally, add edges to bring each coefficient up to $7/9$, splitting at most one multiplier per edge.
For a cubic graph the average number of edges is $(7/9)(3\card V/2)=7\card V/6$.
\end{proof}

\subsection{Simple subgraphs of 4-regular graphs}

The $2/3$ bound for simple spanning subgraphs also holds when the input has parallel edges.
The order restriction excludes the graph on two vertices with four parallel edges, which has no simple 2-edge-connected spanning subgraph.

\begin{corollary}\label[corollary]{cor:simple}
Let $G=(V,E)$ be 4-regular and 4-edge-connected with $\card V\geq3$.
In polynomial time one can construct a convex combination of simple 2-edge-connected spanning subgraphs of $G$ with coefficient $2/3$ on each edge of multiplicity one and $1/2$ on each member of a parallel pair.
\end{corollary}
\begin{proof}
No pair of vertices can be joined by three edges, since their cut would have size at most two.
Replace each parallel pair by an integral edge and give every other edge value $1/2$.
The resulting vector is feasible on the simple graph, since every cut has half its original cardinality as value.
Apply \cref{th:main}.
Each integral edge occurs in every member of positive weight.
Label the edges in each original parallel pair first and second.
Replace each member by two copies of half its weight, using all first edges in one copy and all second edges in the other.
The subgraphs remain simple and 2-edge-connected and have the claimed coefficients.
\end{proof}

\end{document}